\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\OO}{\mathcal O}

\newcommand{\vp}{\varpi}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}

\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\hypersetup{pdfauthor={Ryan Matthew Casper}}
\newcommand{\disk}{\mathcal D}
\newcommand{\cost}{\operatorname{wt}}
\newcommand{\ls}{\log_p^*}
\hypersetup{pdftitle={The maximum number of zeros of a p-adic exponential polynomial}}
\title{The maximum number of zeros\\
of a \texorpdfstring{$p$}{p}-adic exponential polynomial}
\author{Ryan Matthew Casper}
\date{December 14, 2026}
\begin{document}
\maketitle

\begin{abstract}
In 1987, van der Poorten and Rumely gave an upper bound for the number
of zeros of a $p$-adic exponential polynomial on its full disk of
convergence, leaving a gap between their bound and their examples.
We close this gap for nonzero exponential polynomials of order at
most $n$ with frequencies in $\Q_p$ when $3\le n\le p$.
We allow polynomial multipliers over $\C_p$ and count zeros in $\C_p$
with multiplicity. Writing $T_j=j(j+1)/2$ and $T_{b+1}\le n<T_{b+2}$,
the maximum is $bp$, with one more zero when $n=T_{b+2}-1$.
If the frequencies may be
chosen in $\C_p$, the maximum is $p^{n-2}$ for every $n\ge2$.
We determine the least extension degree that suffices to attain it.
For a fixed finite extension $K$ of residue cardinality $q$ and
ramification index $e$, we obtain the upper bound
$q(n+e\log_p n-\frac{e}{p-1}\ls n)+O_K(1)$, attained to within a
bounded error infinitely often. Here $\ls$ counts iterated logarithms.
The proofs use the digit sums of the orders of differentiation.
For the last term we use a recurrence to bound the gaps between
nonzero digits. For polynomials with at most $n\le p$ terms we also
determine how the maximum number of zeros near~1 changes as the
disk grows.
A Lean formalization proves the split and unrestricted maxima on the
open disk, the least extension degree, and the fixed-field bounds
including the iterated logarithmic correction.
\end{abstract}

\section{How many zeros can an exponential polynomial have?}

For example, take $p=11$ and allow order ten. The function
\[
                         (\exp x-1-x)^3
\]
has 33 zeros on the disk $v(x)>1/10$. The four polynomial coefficients
of $1,\exp x,\exp(2x),\exp(3x)$ have degrees $3,2,1,0$, so the order
is indeed ten. The bound of van der Poorten and Rumely
\cite[Corollary~1]{VR} allows 88 zeros. Their example in \S6 gives 22.
We will show that 33 is the most we can get with frequencies in $\Q_{11}$.
If we can choose the frequencies in a finite extension, the answer
can be as large as $11^8$.

Throughout, $v(p)=1$, $v(0)=+\infty$, and $|x|=p^{-v(x)}$ on the
completed algebraic closure $\C_p$ of $\Q_p$. Write
\[
 F(x)=\sum_{i=1}^l P_i(x)\exp(\lambda_i x),\qquad
 \operatorname{ord} F=\sum_{i=1}^l(1+\deg P_i),
\]
where $l\ge1$, the $\lambda_i$ are distinct and $0\ne P_i\in\C_p[x]$.
We use $\operatorname{ord} F$ only for this order. We count every
zero with its analytic multiplicity, including a zero at the origin.

For a subfield $K\subseteq\C_p$ containing $\Q_p$, let $Z_K(n)$ be the
largest number of zeros of a nonzero $F$ on
\[
                \disk=\{x\in\C_p:v(x)>1/(p-1)\}
\]
when $\operatorname{ord} F\le n$ and $\lambda_i\in\OO_K$.
If one frequency is a unit, $\disk$ is the full disk of convergence
\cite[Theorem~1]{VR}. Indeed, we can isolate a nonzero constant
times its exponential by applying
a polynomial in $d/dx$ to $F$. This cannot decrease the radius of
convergence. Given any nonzero list of frequencies in $K$, scaling
the variable by the inverse of a frequency of largest absolute value
puts the full disk in this form. The polynomial case contributes at most
$n-1$ zeros. The examples attaining our maxima can all be taken with a
unit frequency.

\begin{theorem}\label{t:split}
We have $Z_{\Q_p}(2)=1$. For $3\le n\le p$ let $T_j=j(j+1)/2$ and choose
$b$ by $T_{b+1}\le n<T_{b+2}$. Then
\begin{equation}\label{eq:split}
       Z_{\Q_p}(n)=bp+\ind{n+1=T_{b+2}}.
\end{equation}
The same maximum holds on each closed disk $v(x)\ge\rho$ with
$1/(p-1)<\rho\le1/(p-2)$ in this range of $n$.
\end{theorem}

The successive values from order three start with
$p,p,p+1,2p,2p,2p,2p+1,3p$, as far as the prime permits.
Thus the maximum is $p\sqrt{2n}+O(p)$ in this range.
Van der Poorten and Rumely \cite[pp.~13--15]{VR} give the upper bound
$(n-2)p$ and, for $p>n$, an example with
$(\lfloor\sqrt n\rfloor-1)p$ zeros. The corollary states the upper
bound through $n=p$. Their field of definition includes the polynomial
coefficients. The intrinsic estimate in their Theorem~3 depends only on
the normalized frequencies and the order. In the split case the residue
degree is one and each frequency agrees with its Teichm\"uller
representative modulo $p$. Since the definition on p.~8 of \cite{VR}
caps the proximity parameter at one, we get $\varepsilon=1$ and
$F=1$ in their notation. A common translation by a small element of $\Q_p$
avoids zero frequencies without changing any counts. The same comparison
therefore holds with arbitrary multipliers. Formula \eqref{eq:split}
agrees with the upper bound for $n=3$ and improves it for every
$4\le n\le p$.

\begin{theorem}\label{t:universal}
For every prime $p$ and $n\ge2$,
\[
        Z_{\C_p}(n)=p^{n-2}.
\]
The least degree $[K:\Q_p]$ of a finite extension with
$Z_K(n)=p^{n-2}$ is
\begin{equation}\label{eq:degree}
                      \max(1,n-2-\ind{p=2}).
\end{equation}
An unramified extension of that degree suffices.
\end{theorem}

The answer for large orders depends quite differently on a \emph{fixed}
field. Write $q=p^f$ for its residue cardinality and $e$ for its absolute
ramification index. Define $\ls x$ for $x>0$ to be the least $i\ge0$ with
$x\le L_i$, where $L_0=1$ and $L_{i+1}=p^{L_i}$.

\begin{theorem}\label{t:fixed}
For every finite $K/\Q_p$ and $n\ge2$,
\begin{equation}\label{eq:upper}
             Z_K(n)<q\big(n-1+e\ceil{\log_p n}\big).
\end{equation}
More precisely, as $n\to\infty$,
\begin{equation}\label{eq:third}
    Z_K(n)/q\le n+e\log_p n-\frac e{p-1}\ls n+O_K(1),
\end{equation}
and equality to within $O_K(1)$ holds for infinitely many $n$.
In particular,
\begin{equation}\label{eq:limsup}
       \limsup_{n\to\infty}\frac{Z_K(n)/q-n}{\log_p n}=e .
\end{equation}
\end{theorem}

Theorem~3 of \cite{VR} gives $O_K(n^2)$ on inserting the general
digit-sum bound. Indeed their parameter $\varepsilon$ is at least
$1/e$, and $F\le 2\log_p n+O_K(1)$. The upper bound in
\eqref{eq:third} holds uniformly in $n$. The matching construction
picks orders just below powers of $p$. It leaves open the size of
the downward deviations between those orders.

For $K=\Q_p$ there is a closer comparison. By passing to $Y=\exp x$
on closed subdisks and letting their valuation radii decrease to
$1/(p-1)$, we can deduce \eqref{eq:upper} from Lenstra's bound for
the zeros of a sparse polynomial near~1 \cite{Lenstra}.
How much do we gain from the last
term in \eqref{eq:third}? In Section~\ref{s:sparse} we give orders
at which Lenstra's explicit cutoff exceeds the true maximum by
an unbounded amount.

The common starting point is the recurrence for $F^{(j)}(0)$ and the
Newton polygon, as in \cite{VR}. For bounds on smaller disks see also
van der Poorten \cite{V} and Robba \cite{Robba}. In
Section~\ref{s:digits} we build a
multiple of the characteristic polynomial whose coefficients respect
the base-$p$ digits of the index. This gives an upper bound independent
of the field. A triangular array of moments in Section~\ref{s:split}
explains the triangular numbers in \eqref{eq:split}. For the degree
question in Section~\ref{s:degree} we keep track of the rank of the
reduced frequencies. Over a fixed field (Sections~\ref{s:bound}
and~\ref{s:third})
we replace each frequency $\lambda$ by $(\lambda^q-\lambda)/\vp$,
where $\vp$ is a uniformizer. The new recurrence detects the base-$p$
digits responsible for the last term in \eqref{eq:third}.
Section~\ref{s:algorithm} gives a finite computation for a prescribed
disk. In Section~\ref{s:sparse} we use it to count zeros of sparse
polynomials near~1, including the jump when we add the boundary
of the disk in Theorem~\ref{t:near-one}.

\section{Digits in the Newton polygon}\label{s:digits}

We start with the recurrence as in \cite[\S2]{VR}.
Use one factor $X-\lambda_i$ for each of the $1+\deg P_i$
coefficients available at $\lambda_i$. Pad the list with zero roots
to obtain a monic polynomial $g$ of degree $n$. Then
$g(d/dx)F=0$, so
\[
              A_j=F^{(j)}(0)=\Lambda(X^j),\qquad j\ge0,
\]
for a linear functional $\Lambda$ on $\C_p[X]/g$. Conversely, every
functional occurs. In the factor for a root $\lambda$ of multiplicity
$d$, taking the coefficient of $(X-\lambda)^h$, $0\le h<d$, gives
$\binom jh\lambda^{j-h}$ for $j\ge h$ and zero otherwise.
These are the derivatives at zero of $x^h\exp(\lambda x)/h!$.
The Chinese remainder theorem gives the assertion, including
$\lambda=0$. We normalize so that
\begin{equation}\label{eq:normal}
                 \max_{0\le j<n}|A_j|=1.
\end{equation}
The monic recurrence makes all $A_j$ integral.

Write $s(j)$ for the sum of the digits of $j$ to base $p$.
For $\rho>1/(p-1)$ put $\delta=(p-1)\rho-1$. By Legendre's formula
the valuation of the $j$th Taylor term at radius $p^{-\rho}$ is
\begin{equation}\label{eq:criterion}
       v(A_j)+c_\delta(j),\qquad
       c_\delta(j)=\rho j-v(j!)=\frac{s(j)+\delta j}{p-1}.
\end{equation}
By the Newton polygon theorem, as in \cite[\S3]{VR}, the number
of zeros on $v(x)\ge\rho$ is the \emph{last} index minimizing
\eqref{eq:criterion}. The minimum is attained since
$c_\delta(j)\to\infty$. This rule applies to real
$\rho$, by the usual polygon description or by approximation from
below. Once we have a uniform bound on these indices, the number on
$\disk$ is the \emph{first} minimizing index for $\delta=0$.
Indeed the counts increase to the full count as $\delta\downarrow0$,
and a bounded integer count stabilizes. Its index still minimizes
at the limit. An earlier tie would have beaten it for every positive
$\delta$.

\subsection{Polynomials with controlled coefficients}

For a polynomial $B=\sum_j b_jX^j$ put
\[
           \cost(B)=\max_{b_j\ne0}\{s(j)-(p-1)v(b_j)\},
           \qquad \cost(0)=-\infty .
\]
Subadditivity of $s$ gives $\cost(BC)\le\cost(B)+\cost(C)$.
The weight of a sum is at most the larger weight.

\begin{lemma}\label{l:top}
Suppose $m$ gives the zero count by \eqref{eq:criterion}, with the
tie convention above. For each monic polynomial $B$ of degree $m$
and weight at most $s(m)$,
\[
                           v(\Lambda(B))=v(A_m).
\]
In particular $g$ cannot divide $B$.
\end{lemma}
\begin{proof}
For $j<m$ we have
\[
 v(b_j A_j)\ge v(A_j)+\frac{s(j)-s(m)}{p-1}>v(A_m).
\]
The strict inequality follows from $\delta(m-j)>0$ on a closed
subdisk and from the first-index convention on $\disk$.
\end{proof}

\begin{lemma}\label{l:capacity}
Given $a+1$ integral elements of $\C_p$, repetitions allowed, there
is a monic integral polynomial of degree $p^a$ and weight at most one
divisible by the product of their linear factors.
\end{lemma}
\begin{proof}
Start with $H=X-\lambda_0$. To add $\lambda$ replace $H$ by
\[
                        H^p-H(\lambda)^{p-1}H .
\]
The second factor in $H(H^{p-1}-H(\lambda)^{p-1})$ adds the required
root even if $H$ already vanishes there. If $\cost(H)\le1$, a pure
term in $H^p$ has weight at most one by $s(pj)=s(j)$ and integrality.
Every mixed term picks up a multinomial coefficient divisible by $p$.
Thus its weight is at most $p-(p-1)=1$. The multiple of $H$ also has
weight at most one.
\end{proof}

\begin{proposition}\label{p:digits}
If $m=\sum_{a\ge0}m_a p^a$, with $0\le m_a<p$, is the number of zeros on a closed
subdisk as above or on $\disk$, then
\[
                \sum_{a\ge0}(a+1)m_a\le n-1,\qquad m\le p^{n-2}
                \quad(n\ge2).
\]
\end{proposition}
\begin{proof}
First use a closed subdisk. Take $m_a$ copies of the construction
of Lemma~\ref{l:capacity} for each $a$. If the left side were at least
$n$, we could distribute the $n$ roots of $g$ among the lists, filling
unused positions with zeros. The product would have degree $m$ and
weight at most $\sum m_a=s(m)$, contradicting Lemma~\ref{l:top}.
For $r,t\ge1$ we have $p^{r-1}+p^{t-1}\le p^{r+t-1}$. Repeatedly
combining summands gives the second bound. We may now pass to $\disk$
as explained after \eqref{eq:criterion}.
\end{proof}

To attain the bound, put $m=p^{n-2}$. Take $0$ and $n-1$ integral
lifts of an $\F_p$-basis of $\F_{p^{n-1}}$ in the corresponding
unramified extension. Use only constant multipliers.
The matrix of the rows
\begin{equation}\label{eq:moore}
                     0,\quad 1,\quad p,\quad\ldots,\quad p^{n-2}
\end{equation}
of derivatives is invertible modulo $p$. Expanding along the zero
frequency leaves a Moore matrix. A dependence would give a nonzero
additive polynomial of degree at most $p^{n-2}$ vanishing on $p^{n-1}$
elements. Prescribe zero on all but the last row and one there.
The solution is integral. Every earlier positive row with a nonzero
derivative has digit sum at least two. Every later row has digit sum
at least one. Thus $m$ is the first minimum at $\delta=0$, and is
also the last minimum for $0<\delta\le1/m$. This proves the first
assertion of Theorem~\ref{t:universal}. In particular, order two gives
at most one zero, attained by $x\exp x$.

\section{The triangular numbers for split frequencies}\label{s:split}

We prove Theorem~\ref{t:split}. Let $3\le n\le p$ and $m$ be the
count on $\disk$. We need only treat $m\ge n$. Comparing with a unit
among the initial derivatives gives
\begin{equation}\label{eq:costsmall}
           (p-1)v(A_m)+s(m)<n-1 .
\end{equation}
In particular $v(A_m)<1$. Reduce the normalized functional and
recurrence modulo the ideal of elements of valuation strictly greater
than $v(A_m)$ in $\OO_{\C_p}$. The quotient ring $S$ has characteristic
$p$. Here $A_m\ne0$, while
\begin{equation}\label{eq:smaller}
 A_j=0 \quad\text{if }\ s(j)<s(m)
        \quad\text{or if }\ s(j)=s(m),\ j<m.
\end{equation}
This reduction allows the coefficients of the multipliers to have
arbitrary valuations.

In $S[X]$ the reduced characteristic polynomial is
$\bar g=\prod_{u\in\F_p}(X-u)^{d_u}$ with $\sum d_u=n$.
Since $d_u\le p$, we have $X^{p^2}=X^p$ modulo $\bar g$.
A digit at any position $i\ge2$ in $m$ would allow us to replace one
factor $X^{p^i}$ by $X^p$ without increasing the digit sum.
The resulting earlier row contradicts \eqref{eq:smaller}. Write
\[
             m=Bp+A,\qquad B\ge1,\quad A\ge0,\quad s=A+B\le n-2 .
\]
Here and below $A<p$ is the units digit. We will prove
\begin{equation}\label{eq:triangle}
                   n\ge T_{s+1}-T_A=T_{B+1}+(B+1)A .
\end{equation}

Write $w_{u,h}$ for the weight of the coefficient of $(X-u)^h$ in
the reduced functional, $0\le h<d_u$. The Chinese remainder theorem
still applies over $S$ since distinct residues differ by units. Put
\[
             S_h(j)=\sum_{d_u>h} w_{u,h}u^j,\qquad
             r_h=\#\{u:d_u>h\}.
\]
For $0\le d\le t\le s$, expanding $X^d$ at $u$ and using $X^p=u$ in
this factor gives
\begin{equation}\label{eq:pascal}
      A_{(t-d)p+d}=\sum_{h=0}^d\binom dh S_h(t-h)\quad\text{in }S .
\end{equation}
For each $t<s$ all these derivatives vanish. The triangular system
with diagonal entries one gives
\[
                    S_h(j)=0 \quad (0\le j<s-h).
\]
At $t=s$, the $B$ rows with $d=A+1,\dots,s$ vanish and the row $d=A$
does not. Hence at least $B+1$ of the $S_h(s-h)$ are nonzero.
Indeed any $B$ columns on the vanishing rows give an invertible matrix.
With $d=s-i$ use
\[
                \binom{s-i}h=\binom sh\binom{s-h}i\big/\binom si .
\]
Up to units this is evaluation of the polynomials $\binom Xi$,
$0\le i<B$, at distinct elements $s-h$ of $\F_p$. Its determinant
is a unit by the Vandermonde formula.

For every $h$ with $S_h(s-h)\ne0$, the preceding vanishing moments
and another Vandermonde determinant force $r_h\ge s-h+1$.
Mark $B+1$ such positions among $0,\dots,s$. The row lengths $r_h$
are nonincreasing. If a run of $g$ unmarked positions starts at $h$,
their lengths are at least $s-h-g+1$, using the next mark or zero
at the end. Compared with $s+1,s,\dots,1$ we can lose at most
$g,g-1,\dots,1$ at these positions. There are $A$ unmarked positions
in all. Since $\sum T_g\le T_A$,
$n=\sum r_h\ge T_{s+1}-T_A$, as claimed.

It follows that $B\le b$. If $B=b$, the extra cost $(b+1)A$ permits
$A=1$ only at $n=T_{b+2}-1$, and $A\ge2$ is impossible. This proves
the upper bound. For equality put $a=\ind{n+1=T_{b+2}}$ and use
\begin{equation}\label{eq:shortexample}
                         x^a(\exp x-1-x)^b .
\end{equation}
The degree at frequency $u$ is $a+b-u$ for $0\le u\le b$,
so the order is $T_{b+1}+(b+1)a$. In $\exp x-1-x$ the first
nonzero row of digit sum one is $p$. It gives $p$ zeros on $\disk$.
On $v(x)\ge\rho$ with $1/(p-1)<\rho\le1/(p-2)$ we have
$p\rho-1\le2\rho$, and every row after $p$ has strictly larger cost.
Thus this factor still gives $p$ zeros, including the endpoint.
Multiplicities add in \eqref{eq:shortexample}, proving the theorem.

\section{The least extension degree}\label{s:degree}

Let $n\ge2$. Let $K$ now be a finite extension of $\Q_p$, with
uniformizer $\vp$, $v(\vp)=1/e$, and residue field $k$ of size $q=p^f$.
We first settle the question for a specified multiset of $n$ frequencies
in $\OO_K$. Allow all solutions of the corresponding recurrence.
Translation of the frequencies by the same integral element multiplies
$F$ on $\disk$ by a nonvanishing exponential. We may therefore take one
frequency to be zero. Let
\[
 r=\dim_{\F_p}\langle\bar\lambda_i\rangle,\qquad
 h=\text{largest multiplicity of a residue},\qquad
 s_0=\ceil{\log_p h}.
\]
Before translation, $r$ is the affine rank of the residues over $\F_p$.

\begin{lemma}\label{l:tri}
In the monic quotient over $\OO_K$ for $c$ integral roots
$\alpha_1,\dots,\alpha_c$, suppose $B\in\OO_K[X]$ takes values in
$\vp\OO_K$ at all these roots. Then the coefficients of the remainder
of $B^l$ have valuation at least $\max(0,l-c+1)/e$.
\end{lemma}
\begin{proof}
Use the basis $\prod_{i=1}^j(X-\alpha_i)$ for $0\le j<c$.
Multiplication by $X$ is triangular with diagonal $\alpha_i$.
For multiplication by $B$ the diagonal entries are in $\vp\OO_K$.
In a path of length $l$ through the matrix, at most $c-1$ steps
can be strictly off the diagonal. Apply the resulting estimate to
the vector $1$. The basis change is integral in both directions.
\end{proof}

Factors corresponding to different residues are comaximal over
$\OO_K$. Thus we can apply the lemma in each factor separately and
use the smallest of the resulting bounds in the full quotient.
We will also use that $B$ has weight at most one whenever $B$ is an
integral linear combination of powers $X^{p^i}$. All the polynomials
$B^{p^a}$ then have weight at most one, by Lemma~\ref{l:capacity}'s
multinomial argument.

\begin{proposition}\label{p:rank}
Put $M=p^{n-2}$, $a=n-2-r$ and $d=n-1-r-s_0$. Then $d\ge0$.
If $d=0$, the given multiset admits $M$ zeros on $\disk$.
If $d>0$ and it admits $M$ zeros, then
\begin{equation}\label{eq:obstruct}
           e>(p-1)\frac{p^a-h+1}{a+1-s_0}.
\end{equation}
In particular for unramified $K$ the criterion is exactly
$r+s_0=n-1$.
\end{proposition}
\begin{proof}
Write $t=r+s_0$. In $k[X]/\bar g$ the elements
\[
                   1,\quad X,\quad X^p,\quad\dots,\quad X^{p^{t-1}}
\]
are linearly independent.
In the factor with the largest multiplicity, write $X=u+Y$
with $Y^h=0$. The first $s_0$ powers of Frobenius have distinct
nonzero nilpotent parts $Y^{p^i}$. All subsequent powers are constant
in each factor. Evaluation at zero separates $1$, and on $r$
independent residues the next $r$ powers give an invertible Moore
matrix. This proves $d\ge0$. When $d=0$ lift this basis integrally,
and give the functional value one on its last member and zero on
the others. The argument following \eqref{eq:moore} applies.

Suppose $d\ge1$. Starting with these rows, adjoin a row obtained by
multiplying one of the chosen monomials by $X$ whenever the span is
proper. Such a row exists since an $X$-stable subspace containing $1$
is the whole quotient. After $d$ additions we have an integral basis
on lifting, with all indices $j$ satisfying
\[
                s(j)\le 1+d,\qquad j\le p^{t-1}+d<p^{t-1+d}=M .
\]
Here $t\ge1$. Equality in the strict comparison would require
$p=2$ and $t=d=1$, hence $n=3$. A triple, a pair and a singleton,
or three distinct residues in characteristic two all have $t=2$
at that order. By \eqref{eq:normal} some basis value is a unit.
For $M$ to be the first minimum we must have
\begin{equation}\label{eq:strict-d}
                        (p-1)v(A_M)<d .
\end{equation}

Let $V$ lift the monic polynomial whose roots are the elements of the
$\F_p$-span of the residues. It has a lift of weight one and degree
$p^r$. Indeed the polynomial of the span over $k$ is additive.
Starting with $X$, adjoining a basis element $u$ replaces the polynomial
$H$ by $H^p-H(u)^{p-1}H$, which vanishes on the enlarged span.
Lift just its coefficients at powers of $p$.
Now $a\ge s_0$ and $p^a\ge h$. The polynomial $V^{p^a}$ has degree
$M$ and weight one. Lemmas~\ref{l:top} and \ref{l:tri} give
\[
                \frac{p^a-h+1}{e}\le v(A_M)<\frac d{p-1}.
\]
This proves \eqref{eq:obstruct}. Since $p^a-h+1\ge p^a-p^{s_0}+1
\ge a-s_0+1=d$, the inequality is impossible for $e=1$.
\end{proof}

\begin{proof}[Proof of the degree assertion in Theorem~\ref{t:universal}]
Put $a=n-2-r$ as in Proposition~\ref{p:rank}. We have $r\le f$ and
$h\le n-r=a+2$ since at least $r+1$ residues are present.
If $d=0$, then $a=s_0-1$ may be as small as $-1$. For $a\ge1$ we
would need $p^a<h\le a+2$, possible only at $p=2$, $a=1$.
This proves $f\ge n-2-\ind{p=2}$ in this case.

Suppose $d>0$. If $a=0$ then $f\ge n-2$ already. For odd $p$
and $a\ge1$ we have
\[
           (p-1)(p^a-h+1)\ge 2(3^a-a-1)\ge a(a+1)
\]
by induction on $a$. Thus \eqref{eq:obstruct} gives $e>a$.
For $p=2$ we need only $e\ge a$. This is immediate at $a=1$, and
at $a=2$ the unramified case has already been excluded. For $a\ge3$,
\[
                 h\le1+s_0(a-1),\qquad 2^a\ge a^2-1.
\]
For the first inequality use $h\le2^{s_0}$ if $s_0\le1$ and
$h\le a+2$ otherwise. The second follows by induction.
Hence $2^a-h+1\ge(a-1)(a+1-s_0)$ and \eqref{eq:obstruct} gives $e>a-1$.
In all cases $[K:\Q_p]=ef\ge e+f-1$ yields the required lower bound.

For equality use the unramified field of degree
$n-2-\ind{p=2}$ whenever this is positive. Lift a basis of its residue
field and add two copies of zero for odd $p$, three for $p=2$.
This gives $r+s_0=n-1$. The remaining cases are $n=2$ and
$(p,n)=(2,3)$, for which $x^{n-1}\exp x$ suffices.
\end{proof}

\section{A fixed field at arbitrary order}\label{s:bound}

In this section and the next one $K$ is fixed. Write
\[
       D=\max_{0\le j<n}s(j),\qquad
       k_0=\max\bigl(1,\ceil{e(D-1)/(p-1)}\bigr).
\]
For $n\ge2$ we have $1\le D\le(p-1)\ceil{\log_p n}$.

\begin{proposition}\label{p:block}
The count $m$ on $\disk$ or a smaller closed disk satisfies
\[
                         m<q(n-1+k_0).
\]
If $m\ge n$ and the largest residue class has size $R$, then
\begin{equation}\label{eq:large-class}
                \floor{m/q}\le R-1+e v(A_m)<R-1+k_0 .
\end{equation}
\end{proposition}
\begin{proof}
When $m\ge n$, comparing with an initial unit gives
\[
            (p-1)v(A_m)+s(m)<D,\qquad e v(A_m)<k_0.
\]
Write $m=qd+r$, $0\le r<q$. We use the polynomial
\begin{equation}\label{eq:G}
                          G=X^r(X^q-X)^d .
\end{equation}
Its weight is at most $s(m)$. In fact, the term indexed by $i$ in
the binomial expansion has exponent $r+qi+d-i$, and
\[
 s(r+qi+d-i)\le s(r)+s(i)+s(d-i)=s(m)+(p-1)v\binom di .
\]
Thus $v(\Lambda(G))=v(A_m)$ by Lemma~\ref{l:top}. As $X^q-X$ is
zero on the residue field, Lemma~\ref{l:tri} applied separately in
each class gives $v(\Lambda(G))\ge(d-R+1)/e$. This proves
\eqref{eq:large-class}. If $m<n$, the first bound is automatic.
\end{proof}

This gives \eqref{eq:upper}. To see how closely we can approach it
we need only $f$ units, a single frequency of positive valuation, and
a polynomial. For a positive integer $t$ put
\[
               F_0(t)=\max_{1\le h\le t}
               \left(\frac he+\frac{s(h-1)}{p-1}\right).
\]

\begin{lemma}\label{l:strip}
Suppose $L=p^a$, $1\le t<L$, and $a>F_0(t)+1/(p-1)$. Then
\[
                         Z_K(L-t+f+1)\ge qL.
\]
\end{lemma}
\begin{proof}
Take $\lambda_1,\ldots,\lambda_f$ lifting a basis of the residue field
over $\F_p$. A Moore matrix as in \eqref{eq:moore} gives $c_i\in\OO_K$
such that
\[
 B_j=\sum_{i=1}^f c_i\lambda_i^j,\qquad
 B_L=1,\qquad B_{p^iL}=0\quad(1\le i<f).
\]
Also $B_{qL}\equiv1\bmod\vp$. From the function
\[
               \sum_{i=1}^f c_i\exp(\lambda_i x)-\vp^{-L}\exp(\vp x)
\]
subtract its Taylor polynomial through degree $L-t-1$. Here we
use the derivatives before the normalization \eqref{eq:normal}.
The first $L-t$ vanish. For $j\ge L-t$ we have
$A_j=B_j-\vp^{j-L}$, so $A_L=0$. For $1\le h\le t$,
\[
 v(A_{L-h})+\frac{s(L-h)}{p-1}
       =-\frac he+a-\frac{s(h-1)}{p-1}>\frac1{p-1}.
\]
Above $L$ the derivatives are integral. Between $L$ and $qL$ the
only indices of digit sum one are the $p^i L$ with $1\le i<f$, and
the derivatives there have positive valuation. The derivative at $qL$
is a unit. This gives first minimum $qL$, as required.
\end{proof}

Taking $t=e(a-\ceil{\log_p(ea+1)}-2)$ for large $a$ already
gives \eqref{eq:limsup}. We next choose the orders more sparsely.
Choose a positive integer $A$ with $p^A\ge e(1+A)$. Take
$t_0\ge e(1+A)$ so large that $p^{\floor{t/e}}>t$ for every
$t\ge t_0$. Set $b_j=\floor{t_j/e}$ and take
\[
                  t_{j+1}=p^{b_j}+t_j .
\]
Then $t_j<p^{b_j}$. In the definition of $F_0(t_{j+1})$ the first
block, $h\le p^{b_j}$, has maximum $p^{b_j}/e+b_j$.
In the remaining block $s(h-1)=1+s(h-p^{b_j}-1)$.
Its maximum is strictly larger. Hence
\begin{equation}\label{eq:thin}
  F_0(t_j)-t_j/e=F_0(t_0)-t_0/e+j/(p-1).
\end{equation}
Inductively $t_j\ge e(L_j+A)$ for the towers defining $\ls$.
Indeed $b_j\ge L_j+A$ gives $p^{b_j}\ge eL_{j+1}$.
Thus $j\le\ls t_j$.
With $a=\floor{F_0(t_j)+1/(p-1)}+1$ and $n=p^a-t_j+f+1$,
we have $t_j<n\le p^a$ for large $j$.
Lemma~\ref{l:strip} and \eqref{eq:thin} give
\begin{equation}\label{eq:lowthird}
  Z_K(n)/q-n\ge t_j-f-1
            \ge e\log_p n-\frac e{p-1}\ls n-O_K(1).
\end{equation}
It remains to show that even an arbitrary set of frequencies cannot
improve this estimate by an unbounded amount.

\section{Why an iterated logarithm occurs}\label{s:third}

Write $m=qd+r$ as in \eqref{eq:G}. We would like to use a recurrence
at index $d$ in place of the original one at $m$. Taking every
$q$th term would replace each unit frequency by another unit.
Applying \eqref{eq:G} at \emph{every} index $qj+r$ first puts all
frequencies in the maximal ideal. We can then divide them by $\vp$.

\subsection{Changing the frequencies}

Put $Y=X^q-X$ and set
\[
 B_j=\Lambda(X^r Y^j),\qquad a_j=\vp^{-j}B_j,\qquad
 z_i=(\lambda_i^q-\lambda_i)/\vp\in\OO_K.
\]
Here and below the list $\lambda_1,\ldots,\lambda_n$ includes
repetitions. The characteristic polynomial
\[
                         G(Z)=\prod_{i=1}^n(Z-z_i)
\]
annihilates the sequence $(a_j)$. Indeed $G(Y/\vp)$ is divisible
by $g(X)$, one linear factor at a time, even for repeated roots.

On $\disk$ the index $d$ is the first minimum of $v(B_j)+s(j)/(p-1)$.
To see this, the same binomial calculation as in \eqref{eq:G}
bounds the weight of $X^rY^j$ by $s(r)+s(j)$. By comparing each
monomial with the minimum at $m$ we get
\[
 v(B_j)+\frac{s(j)}{p-1}\ge v(A_m)+\frac{s(d)}{p-1}.
\]
The inequality is strict if $j<d$, and equality holds for $j=d$
by Lemma~\ref{l:top}. In particular $a_d\ne0$.

Suppose $d\ge n$ and put
\[
              t=d-n+1,\qquad b=\ceil{\log_p d}.
\]
For $1\le h\le d$, complementing $d-h$ in $p^b-1$ gives
\[
          s(d-h)+1+s(h-1)\le(p-1)b+s(d).
\]
Indeed, adding $d$ to that complement gives $p^b+h-1$.
Consequently
\begin{equation}\label{eq:back}
 \frac{|a_d|}{|a_{d-h}|}\le|\vp|^k
 \quad\Longrightarrow\quad
 (p-1)(h+k)+e\,s(h-1)\le(p-1)eb
\end{equation}
for $k\ge0$ and $a_{d-h}\ne0$. This follows by inserting
$v(B_j)=j/e+v(a_j)$ in the strict comparison above.

\subsection{A large term in each progression}

For each power $P$ of $p$ we need a term at least as large as $a_d$
whose index is congruent to $d$ modulo $P$. The recurrence gives one
early in the sequence. How early depends on the precision needed to
detect $a_d$.

\begin{lemma}\label{l:progression}
Let $(a_j)$ satisfy a monic recurrence of degree $n$ with roots in
$\OO_K$. Suppose $w$ is a positive integer with
$|\vp|^w|a_j|<|a_d|$ for every $j$. For each $P=p^i$, $i\ge0$,
there is a $j$ such that
\[
   0\le j\le d,\quad j\equiv d\pmod P,\quad
   j<n+qwP,\quad |a_j|\ge|a_d|.
\]
\end{lemma}
\begin{proof}
We construct a monic polynomial $D(Z^P)$ of degree at most $n+qwP$
divisible by the characteristic polynomial modulo $\vp^w$.
For each residue class with $c>0$ roots take a lift $\alpha$ of
the residue and divide the roots into $\ell=\ceil{c/P}$ blocks of
size at most $P$. If $G_i$ is the product of the factors in block $i$,
then each $G_i$ divides $V=Z^P-\alpha^P$ modulo $\vp$.

It follows that $G_1\cdots G_\ell$ divides $V^{\ell+w-1}$ modulo
$\vp^w$. In fact, write $V=G_1U+\vp R$ and multiply by
$V^{\ell+w-2}$. In the first summand use the assertion for the
remaining $\ell-1$ blocks. In the second use it for the original
blocks at precision $w-1$. This induction starts with no blocks
or precision zero. The degree used for this class is
$P(\ell+w-1)<c+wP$. Multiplication over the classes proves the claim.

Choose the least $j$ in the indicated congruence class with
$|a_j|\ge|a_d|$. If $j\ge\deg D(Z^P)$, multiply $D(Z^P)$ by a
power of $Z$ to make its degree $j$ and apply $Z^i\mapsto a_i$.
All terms below the monic term have absolute value less than
$|a_d|$. Yet the recurrence and the error bound give absolute
value less than $|a_d|$ for the whole expression, a contradiction.
\end{proof}

\subsection{The precision and the digits}

Let $H$ be the largest $h\in[0,d]$ with $|a_{d-h}|\ge|a_d|$.
Since the recurrence has integral coefficients, some term among
the first $n$ has absolute value at least $|a_d|$. Thus $H\ge t$.
Put
\begin{equation}\label{eq:budget}
       x=H-1,\qquad W=(p-1)(eb-t)-e\,s(x).
\end{equation}
By \eqref{eq:back} at $h=H$, $0\le H-t\le W$.
In particular, if $s(x)$ is large, the first term of absolute value
at least $|a_d|$ must be close to index $n-1$.

We can take $w=(e+1)(W+1)$ in Lemma~\ref{l:progression}.
It suffices to check the first $n$ terms. A failure there gives
$t\le h\le H$ satisfying \eqref{eq:back} with $k=w$. But
$s(x)\le s(h-1)+s(H-h)\le s(h-1)+W$, so
$(p-1)w\le(e+1)W$, which is impossible.
The point of using $W$ here is that the required precision can
be bounded even when $eb-t$ is large.

Suppose the digit of $x$ at position $r$ is nonzero. We claim that
\begin{equation}\label{eq:gap}
             r\ll_K (S+W+1)^2,\qquad S=1+(x\bmod p^r).
\end{equation}
Let $P$ be the least power of $p$ greater than $S$, so $P\le pS$.
With $h=d-j$, Lemma~\ref{l:progression} gives
\[
        P\mid h,\qquad 0\le H-h\le L:=W+qwP,\qquad
        |a_{d-h}|\ge |a_d| .
\]
If $P>p^r$ or $L\ge p^r$, the assertion follows immediately.
Otherwise write $x=up^r+S-1$ with $u\ge1$. Since $S<P$ and
$P\mid p^r$, the multiple $h$ is at most $up^r$.
Write $h=up^r-i$ with $0\le i\le L<p^r$. Thus $h>0$, and
\[
 s(h-1)=s(u-1)+(p-1)r-s(i)
       \ge s(x)-s(S-1)-1+(p-1)r-s(i).
\]
Combining \eqref{eq:back} at $k=0$ with \eqref{eq:budget} gives
\[
             e(p-1)r\le W+(p-1)L+e(S+L).
\]
This proves \eqref{eq:gap}.

\begin{proof}[Completion of the proof of Theorem~\ref{t:fixed}]
Build $x$ from zero by adding $s(x)$ powers of $p$, in increasing
order with repetitions. Write $Y$ for the partial sum plus $W+2$.
By \eqref{eq:gap}, each addition increases $Y$ by at most
$p^{C_K Y^2}$ with $C_K$ fixed. Choose an integer $A$ large enough
that $A(Y+p^{C_K Y^2})^2\le p^{A Y^2}$ for all $Y\ge1$.
Each step then increases $\ls(AY^2)$ by at most one. Hence
\[
 e\,\ls t\le e\,\ls H\le e\,s(x)+e\,\ls\big(A(W+2)^2\big)
       \le e\,s(x)+W+O_K(1).
\]
The last inequality uses $\ls z\le 1+\ceil{\log_p z}$ for $z\ge1$.
By \eqref{eq:budget} we have proved
\[
                    t\le eb-\frac e{p-1}\ls t+O_K(1).
\]
We may suppose $d\ge n$ and $t\ge(e/2)\log_p n$, since otherwise
\eqref{eq:third} follows directly for large $n$. By \eqref{eq:upper}
we have $d=n+O_K(\log n)$, so $b=\log_p n+O_K(1)$ and
$\ls t=\ls n+O_K(1)$. For the latter, $t$ lies between
$\log_p\log_p n$ and $n$ for large $n$. Since $m/q<n+t$,
this proves \eqref{eq:third}. The matching subsequence was given
in \eqref{eq:lowthird}.
\end{proof}

\section{Finite computation on a prescribed disk}\label{s:algorithm}

For a given nonzero polynomial $G$ with algebraic coefficients, Henriksson
\cite[Lemma~8]{Henriksson} gives a finite procedure to count the
zeros of $G(x,\exp x)$ on $\disk$ away from the origin. Here we fix a list of
frequencies and ask which counts occur as the multipliers vary.
We include the origin as before.

Let $K/\Q_p$ be finite and $n\ge1$. Write $Z_K(n,\rho)$ for
the maximum on $v(x)\ge\rho$,
$\rho>1/(p-1)$. For the open disk use $\delta=0$ with the first-index
tie rule. In both cases call the index selected by
\eqref{eq:criterion} the leading index.

\begin{proposition}\label{p:precision}
Fix a list of $n$ frequencies in $\OO_K$, repetitions allowed.
The set of counts for all nonzero solutions of its recurrence has
exactly $n$ members. It is determined by the characteristic polynomial
over $\OO_K/\vp^{k_0}$, the valuation scale $1/e$, and the costs
$c_\delta(j)$ for $0\le j<q(n-1+k_0)$. Each count is attained with
multipliers in $K$.
\end{proposition}
\begin{proof}
Write $H=q(n-1+k_0)$ and form the $H$ by $n$ matrix whose $j$th
row consists of the coefficients of $X^j\bmod g$ in the monomial basis,
starting with $j=0$. Its first $n$ rows form the identity. A vector
of initial derivatives yields the moments by matrix multiplication.
By Proposition~\ref{p:block} the matrix includes the leading index.

Choose a column, record its leading index, and use it to eliminate
the other entries in that row. Continue on the remaining columns.
The resulting $n$ columns have distinct leading indices.
In any nonzero linear combination over $\C_p$ compare the least costs
of the columns after scaling by their coefficients. Among the columns
of smallest cost choose the one with the preferred leading index.
At that index every other scaled column has strictly greater cost,
so this term survives addition. No preferred tie can occur elsewhere.
Thus these $n$ indices are all the possible counts, and elimination
over $K$ attains each of them.

If we change $g$ modulo higher powers while keeping its reduction
modulo $\vp^{k_0}$ fixed, each normalized moment of index $j\ge n$
changes by an element of valuation at least $k_0/e$. The initial
moments do not change. For the later indices an error costs at least
\[
       k_0/e+c_\delta(j)\ge(D+\delta j)/(p-1),
\]
which loses to an initial unit, also in the case of a tie on the
open disk. Thus all counts are preserved.
\end{proof}

Here is one way to carry out the elimination at the stated precision.
We keep the matrix congruent modulo $\vp^{k_0}$ to the result of
invertible integral column operations on the original matrix.
Put $B=(1+\delta n)/(p-1)$ and $C=(D+\delta(n-1))/(p-1)$.
First record and remove the identity rows and corresponding columns
of cost below $B$, including equality on the open disk. These indices
lead their columns because all later rows have cost at least $B$.
The removed rows stay exactly zero on the surviving columns.
In the remaining matrix an error divisible by $\vp^{k_0}$ in any row
has cost at least $B+k_0/e\ge C+\delta/(p-1)$. Equality with $C$
can occur only in a later row on the open disk, where an initial unit
is preferred.

Choose an entry of globally least cost with the prescribed tie rule,
treating zeros modulo $\vp^{k_0}$ as having infinite cost. In its row,
if $a$ is the pivot and $b$ is another entry, then $v(b)\ge v(a)$.
Solve $az=b\bmod\vp^{k_0}$ and subtract $z$ times the pivot column.
Any solution suffices. Lift $z$ to $\OO_K$ and perform that same
column operation on the original integral matrix at this step.
The residual entry $b-az$ vanishes modulo $\vp^{k_0}$, so setting
it to zero costs only the allowed error. This comparison uses the
chosen lift throughout and requires no exact division by $a$. Integral
column operations preserve independence modulo $\vp$ on the initial
rows, so each combination with a unit coefficient still has an initial
unit. This justifies the same reasoning at each later step.

To compute the maximum over all frequency lists we can enumerate the
possible characteristic polynomials in the truncated ring. For each
residue $u$ choose a lift $\tilde u$ and put $Y=X-\tilde u$.
The product for a class of size $c$ has coefficient divisible by
$\vp^i$ at $Y^{c-i}$. It therefore takes at most
$q^{k_0(k_0-1)/2}$ values for fixed $c$. Starting with $1$, append one
linear factor at a time, retaining each distinct product just once.
With all $q$ classes and all choices of their sizes, the number of
states is at most
\[
                   (n+1)^q q^{q k_0(k_0-1)/2}.
\]
Each state has at most $q^{k_0}$ candidate factors to try.
Even a search through all possible modular quotients at a pivot
takes at most $q^{k_0}$ trials. Since $k_0=O_K(1+\log n)$ and the
matrix dimensions grow at most linearly in $n$ for fixed $K$, the
computation uses $\exp(O_K(\log^2 n))$ ring operations and comparisons
of costs. We assume exact comparisons for a prescribed real radius.
For rational $\rho$ one can use rational
arithmetic in the comparisons.

In particular the maxima can be attained with $n$ distinct frequencies.
Lift the original list to distinct representatives of its classes
modulo $\vp^{k_0}$. We may prescribe one of them to be a unit after
translating the list if necessary. For $K=\Q_p$ use nonnegative integer
representatives. Exact elimination then takes place over $\Q$ and gives
rational multipliers. Any zero multipliers can be changed to sufficiently
small nonzero ones since strict dominance over the perturbation is
needed on only finitely many rows.

\subsection{A test in the residue field}

For $n\le p$ and $K$ unramified we have $k_0=1$. We will need
the following simpler test for a fixed list in $\Z_p$.
Put $R_j=X^j\bmod\bar g$ over $\F_p$. For $n\le m<p^2$,
the count $m$ occurs precisely when
\begin{equation}\label{eq:row}
 \begin{gathered}
 c_\delta(m)\le (n-1)\rho,\qquad
 R_m\notin\operatorname{span}_{\F_p}\{R_j:0\le j<p^2,\ j\prec m\}.
 \end{gathered}
\end{equation}
Here $\rho=(1+\delta)/(p-1)$ and $j\prec m$ means smaller cost or
equal cost with preferred index. On the open disk the span condition
forces strict inequality in the cost bound. In case of equality all
$n$ initial rows would precede $m$, and they span the quotient.
For the necessity use the quotient
$S$ of Section~\ref{s:split}. The same comparison with an initial unit
gives $v(A_m)<1$ and all the competing rows vanish in $S$.
As before, any index at least $p^2$ can be reduced to a smaller one
of no larger digit sum via $X^{p^2}=X^p$. The cost strictly decreases
for $\delta>0$. At $\delta=0$ the earlier index is preferred.
Thus no leading index is lost by the cutoff.

For sufficiency prescribe $1$ on $R_m$ and $0$ on the specified
competitors using an $\F_p$-linear functional. Lift the first $n$
values to integers, lifting zeros to zero. Competitors of index
$j\ge n$ have derivatives divisible by $p$, also beyond the cutoff
by the same reduction. This suffices since
\[
 c_\delta(m)-c_\delta(j)
     \le\frac{n-1+\delta(n-1)-1-\delta j}{p-1}<1\qquad(j\ge n).
\]
The initial competitors vanish exactly. The largest count is at least
$n-1$ by setting all but the last initial derivative to zero.

\section{Polynomials with few terms near 1}\label{s:sparse}

Let $D_n(r)$ be the largest number of zeros on $v(Y-1)\ge r>0$ of
a nonzero polynomial over $\C_p$ with at most $n$ terms.
For $n\ge2$, Lenstra \cite[Theorem~3 and \S3]{Lenstra} gives an
explicit bound for these counts with his $k=n-1$. In the notation of
Rojas \cite[Theorem~2]{Rojas} for one equation in one variable this
is $C_p(n,1,(r))$. Multiplying by a monomial has no effect here,
and a sufficiently small additional term preserves the count.
We count geometric zeros on the disk, including those outside the
field of the coefficients.

\subsection{Lenstra's cutoff at the open disk}

Put $r_0=1/(p-1)$. For every $n\ge2$ and real $r>r_0$ we have
\begin{equation}\label{eq:transfer}
                  D_n(r)=Z_{\Q_p}(n,r).
\end{equation}
Indeed $Y=\exp x$ identifies $v(x)\ge r$ with $v(Y-1)\ge r$,
with inverse $x=\log Y$, preserving multiplicities. Substituting
$Y=\exp x$ gives one inequality. For the reverse inequality we
could use the distinct nonnegative integer frequencies of
Section~\ref{s:algorithm}. The following approximation gives us
the comparison with Lenstra independently of that computation.

For $F$ as in Section~1 with $\lambda_i\in\Z_p$, choose nonnegative
integers $a_i\equiv\lambda_i\bmod p^L$ and form
\[
 Q_L(Y)=\sum_i Y^{a_i}P_i\left(\frac{Y^{p^L}-1}{p^L}\right).
\]
The $i$th summand uses only the exponents $a_i+jp^L$ for
$0\le j\le\deg P_i$, so $Q_L$ has at most $n$ terms.
In the Gauss norm $\|\sum b_jx^j\|_r=\max_j|b_j|p^{-rj}$,
$\exp((a_i-\lambda_i)x)$ tends to 1 and $(\exp(p^Lx)-1)/p^L$
tends to $x$. Indeed the terms of degree $j\ge2$ in the latter
series have weighted valuation at least $r+(j-1)(L+r-r_0)$.
Thus for large $L$,
\[
           \|Q_L(\exp x)-F(x)\|_r<\|F\|_r .
\]
In particular $Q_L$ is nonzero and the indices attaining the norm
are unchanged. By the Newton polygon rule of Section~\ref{s:digits}
the last such index counts the zeros on the closed disk with
multiplicity. For rational $r$ this is the Weierstrass degree after
scaling to the unit disk. At irrational $r$ the maximum is unique
and persists for all sufficiently close rational radii, since the
series converges on a larger disk. Squeezing between two such disks
gives the same count. This proves
\eqref{eq:transfer}.

Write $k=n-1$. Lenstra's $C(p,k,r)$ \cite[pp.~281--282]{Lenstra}
is the largest integer $m\ge0$ satisfying
\[
 mr-V_k(m)\le\max_{0\le i\le k}\{ir-v(i!)\},\qquad
 V_k(m)=\sum_{\ell\ge1}\min\{k,\floor{m/p^\ell}\}.
\]
Indeed, if $j$ summands reach the cap $k$, the remaining sum is
$v(\floor{m/p^j}!)$ by Legendre's formula. This gives Lenstra's
$\ord_p d_k(m)=jk+v(\floor{m/p^j}!)$.
Put $E(m)=m-(p-1)V_k(m)$ and $H=\max_{0\le i\le k}s(i)$,
the digit bound $D$ of Section~\ref{s:bound}.

\begin{proposition}\label{p:lenstra}
The cutoff is constant for $r$ sufficiently close to $r_0$ from above.
Its limiting value is
\[
 B_p(n)=\max\bigl(\{k\}\cup\{m>k:E(m)<H\}\bigr).
\]
We have
\[
 Z_{\Q_p}(n)\le B_p(n)<p\bigl(k+\ceil{\log_p n}\bigr).
\]
For each fixed $p$ the difference $B_p(n)-Z_{\Q_p}(n)$ is unbounded.
\end{proposition}
\begin{proof}
With $\delta=(p-1)r-1>0$ the test becomes
\[
 E(m)+\delta m\le\max_{0\le i\le k}\{s(i)+\delta i\}.
\]
Every $m\le k$ passes since $V_k(m)=v(m!)$ there. For $m>k$
we need $E(m)\le H-\delta(m-k)<H$. Conversely, if $E(m)<H$,
choose $i_*$ with $s(i_*)=H$. Then $m>k$ passes whenever
$0<\delta\le(H-E(m))/(m-i_*)$.

Write $m=pu+a$, $0\le a<p$. If $u\ge k$, keeping only the first
cap in $V_k(m)$ gives
\[
 V_k(m)\le k+v(u!),\qquad E(m)\ge(p-1)(u-k)+a+s(u).
\]
Since $H\le(p-1)\ceil{\log_p n}$, we obtain
$C(p,k,r)\le p(k+\ceil{\log_p n})-1$ for every $r>r_0$.
Only finitely many indices can pass, so the formula for $B_p(n)$
and stabilization follow. Every finite collection of zeros of a
given $F$ on $\disk$ lies in a single disk $v(x)\ge r$ with $r>r_0$
rational and close enough to $r_0$ for the cutoff to have stabilized.
By \eqref{eq:transfer} and Lenstra's theorem their total multiplicity
is at most $B_p(n)$.

To see how large the cutoff can be, take
\[
 t=p^j,\qquad h=t+3,\qquad k=p^h,\qquad n=k+1,\qquad
 m=p(k+t),\qquad j\ge1.
\]
Now $H=s(k-1)=(p-1)h$. Since $k+t<pk$, all caps after the first
are inactive. Using $s(k+t)=2$ we get
\[
 E(m)=(p-1)t+2,\qquad H-E(m)=3p-5\ge1 .
\]
Thus $B_p(n)\ge p(k+h-3)$. Since $\log_p n=h+o(1)$,
\eqref{eq:third} with $q=p$ and $e=1$ gives
\[
 B_p(n)-Z_{\Q_p}(n)\ge\frac{p}{p-1}\ls n-O_p(1).
\]
The right side tends to infinity along these orders.
\end{proof}

\subsection{The maximum on larger disks}

\begin{theorem}\label{t:near-one}
Suppose $1\le n\le p$. Let $P$ be the smallest power of $p$,
including $1$, with $\rho=Pr>1/(p-1)$. Then
\[
                          D_n(r)=P Z_{\Q_p}(n,\rho) .
\]
Here $Z_{\Q_p}(1,\rho)=0$. In particular for $3\le n\le p$
and each power $Q$ of $p$, including $1$, the maximum on
$v(Y-1)>1/(Q(p-1))$ equals $Q(bp+\ind{n+1=T_{b+2}})$.
On the closed disk obtained by replacing $>$ by $\ge$ it equals
$pQ(n-1)$.
\end{theorem}
\begin{proof}
For a series on $v(Z)\ge r$ let $\|\cdot\|_r$ denote its Gauss norm
and $I_r$ the last index attaining that norm. The change $Y=\exp x$
for $v(x)\ge\rho$ has inverse $x=\log Y$. The linear terms dominate
in the two changes between $x$ and $Y-1$, so the norm and last
index are preserved. Thus \eqref{eq:transfer} gives the case $P=1$
for $n\ge2$. The case $n=1$ is immediate for every $P$.

Suppose $P>1$. Write $Z=Y-1$, $W=(1+Z)^P-1$. At valuation radius
$r$ the polynomial $W$ has norm $p^{-\rho}$ and last index $P$.
Indeed at every step $(1+Z)^p-1$ the input valuation radius is
at most $1/(p-1)$, so the term of degree $p$ wins even at equality.
The nonzero summands in $\sum_{d=0}^{P-1} Z^d G_d(W)$ have norms
$p^{-dr}\|G_d\|_\rho$ and last indices $d+P I_\rho(G_d)$.
The indices are distinct modulo $P$, so the largest of them among
terms of maximal norm survives. Substituting $Y^P$ for $Y$ in
a realizing polynomial gives the lower bound.

For the upper bound write the polynomial as
\[
 \sum_{u=0}^{P-1} Y^u f_u(Y^P)
   =\sum_{d=0}^{P-1}Z^d G_d(W),\qquad
             G_d(W)=\sum_u\binom ud f_u(1+W).
\]
Put $m=Z_{\Q_p}(n,\rho)$, which is at least $n-1$.
Every $G_d(Y-1)$ has at most $n$ terms. To exceed $Pm$ some term
of maximal norm must have $d>0$ and $I_\rho(G_d)=m$.
Writing $H=\|G_d\|_\rho$, we have
\[
                 \|G_i\|_\rho\le p^{(i-d)r}H,\qquad
                 \|G_0\|_\rho<H.
\]
We will save the terms in a largest class without losing any zeros.
Write $l$ for the size of that class. If we can then
realize the same count using at most $l$ distinct frequencies,
multiplication by $x$ will add a zero within our original order.

Choose a largest class $f_{u_*}$ with $l$ terms. Subtracting
$\binom{u_*}dG_0$ from $G_d$ preserves its norm and last index and
eliminates this class. Thus $k=n-l\ge1$ and $Z_{\Q_p}(k,\rho)=m$.
Since $m\ge n-1\ge k$, we must have $k\ge3$.

The inverse binomial matrix is integral. Hence every $f_u(1+W)$
has norm at most $p^{(P-1-d)r}H<p^\rho H$.
The first $l$ derivatives at zero of $f_u(\exp x)$ have absolute
value at most $p^{(l-1)\rho}\|f_u(1+W)\|_\rho$. Since $f_u$ has at
most $l$ terms, the derivative sequence satisfies a monic integral
recurrence of order at most $l$. The bound therefore holds for every
derivative. The derivative of order $m$
of $G_d(\exp x-1)$ has absolute value $p^{c_\delta(m)}H$, so
\[
                           c_\delta(m)<l\rho .
\]

Put $h_0=\lfloor c_\delta(m)/\rho\rfloor<l$. By Theorem~\ref{t:split}
and containment, $m<p^2$. Take an annihilator and a functional
realizing the row test \eqref{eq:row} at order $k$.
Every index relevant to the test, including $m$, has the form $Bp+A$
with $0\le A,B<p$ and
\[
              c_\delta(Bp+A)=\rho(A+B)+\delta B\le c_\delta(m).
\]
Thus $A+B\le h_0<l\le p$. By \eqref{eq:pascal} only moments $S_h(j)$
with $h+j\le h_0$ matter. Retain the $h_0+1$ residues of largest
multiplicity, or all if there are fewer. If we drop an active residue
at level $h$, its multiplicity exceeds $h$, so all $h_0+1$ retained
residues are active at that level. In this case solve a Vandermonde
system on the retained residues to reproduce
$S_h(0),\dots,S_h(h_0-h)$. The levels have independent weights.
Restore the order to $k$ if necessary by increasing a retained
multiplicity and giving the extra positions weight zero. This keeps
the moments unchanged and every multiplicity at most $k\le p$.

Use the sufficiency of \eqref{eq:row} with a single integral lift for
each retained residue. This realizes $m$ with at most $h_0+1\le l$
frequencies. Multiplication by $x$ adds one zero at a cost of at most
$l$ in the order, contradicting the definition of $m$.

Finally, let $r$ decrease to $1/(Q(p-1))$ from above and apply
Theorem~\ref{t:split}. This gives the open count by exhaustion,
with equality already on a smaller closed disk. At the threshold
itself $P=pQ$ and $\rho=p/(p-1)$. For $j\ge n$,
$c_\delta(j)=j+s(j)/(p-1)>(n-1)p/(p-1)$ since $n\le p$.
Thus the maximum there is $n-1$ before multiplication by $P$.
\end{proof}

\section*{Formalization}

The Lean developments use analytic multiplicity on $\disk$.
The declarations in \texttt{Expo.PadicDisk} are
\texttt{split\_two} and \texttt{split\_maximum} for the open-disk
part of Theorem~\ref{t:split}, \texttt{unrestricted\_maximum}
and \texttt{minimum\_degree} for the maximum and least degree in
Theorem~\ref{t:universal}, \texttt{fixed\_envelope} for
\eqref{eq:upper} and \eqref{eq:limsup}, and \texttt{third\_term}
for the upper bound in \eqref{eq:third} and the matching subsequence.
In the last statement
$\floor{Z_K(n)/q}$ and $\ceil{\log_p n}$ replace the corresponding
real quantities at a cost of at most $1+e$ in the error bound.

Repeated frequencies may be collected and unused slots dropped.
The statements allow finite sets of zeros with assigned multiplicities
bounded by the analytic orders. A greatest total is therefore exactly
the maximum counted with multiplicity. The formal proofs use power and
binomial moment interpolation for the split lower bound and a polynomial
remainder argument for the least degree. The statement of
\texttt{minimum\_degree} specifies only the least degree.
The witnessing extension is unramified by the full residue orbit
in the construction and the degree formula.
The criterion for a specified multiset in Proposition~\ref{p:rank},
the closed-disk results, the computation in Section~\ref{s:algorithm}
and the results of Section~\ref{s:sparse} are proved in the text
and lie outside these six declarations.

\paragraph{Acknowledgment.}
OpenAI Astra agents assisted substantially with the mathematical
development, Lean formalization, manuscript preparation, and review.
Gemini assisted with the literature search and manuscript review.

\end{document}